\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1.2in]{geometry}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\RP}{\mathbb{RP}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\one}{\mathbf{1}}
\newcommand{\Ksix}{31}

\title[Borsuk numbers of real projector sets]{The Borsuk number of the projector set of $\R^5$, and bounds for the projector sets of $\R^k$}
\author{Dev Pratap Singh}
\date{31 December 2026}


\begin{document}

\begin{abstract}
Let $X_k$ be the set of rank-one orthogonal projectors of $\R^k$, a copy of real projective space
$\RP^{k-1}$ in a Euclidean space of dimension $d_k=k(k+1)/2-1$. A recent theorem shows that $X_4$
cannot be covered by $d_4+1=10$ sets of smaller diameter, so that Borsuk's partition conjecture fails
in dimension nine. Given the results of that paper, we show that for every $k\ge4$ the set $X_k$ needs
at least $d_k+2$ parts (new for $5\le k\le8$; for $k\ge10$ measure bounds give more). We then construct an explicit cover of $X_5$ by $16$ sets of smaller diameter.
Hence, given those results, the Borsuk number of $X_5\subset\R^{14}$ is exactly $16=d_5+2$. For $k=6$ we prove
$22\le b(X_6)\le\Ksix$ (the lower bound again given those results). The covers are nearest-line partitions of projective space whose cells contain no
two orthogonal lines; this property is reduced to a finite check on extreme rays and verified in exact
integer arithmetic. Such a partition with $K$ lines always yields a triangulation of $\RP^{k-1}$ with at
most $K$ vertices, and the values $3,6,11,16$ of $b(X_k)$ for $k=2,3,4,5$ coincide with the minimum
numbers of vertices of triangulations of $\RP^{k-1}$ for these four values; the two quantities differ
for large $k$.
\end{abstract}

\maketitle

\section{Introduction and results}

For a bounded set $Y$ of positive diameter in a Euclidean space, let $b(Y)$ be the least number of
subsets of strictly smaller diameter that cover $Y$. Borsuk \cite{Borsuk} asked whether $b(Y)\le d+1$
for every such $Y\subset\R^d$. Kahn and Kalai \cite{KK} disproved this in high dimensions, and a
series of later works lowered the dimension of finite counterexamples to $64$ \cite{Bondarenko,JB}, to $63$ (see \cite{OAI}) and to $44$ \cite{K2}.
In September 2026 a compact counterexample in dimension nine was announced \cite{OAI}: the set of rank-one
orthogonal projectors of $\R^4$.

Throughout, $k\ge2$, and
\[
 X_k=\{uu^{\mathsf T}: u\in\R^k,\ \|u\|=1\},\qquad N_k=\frac{k(k+1)}2,\qquad d_k=N_k-1 .
\]
The set $X_k$ lies in the affine space of symmetric $k\times k$ matrices of trace one, which with the
Frobenius norm is a Euclidean space of dimension $d_k$. The map $[u]\mapsto uu^{\mathsf T}$ identifies
$\RP^{k-1}$ with $X_k$, and
\begin{equation}\label{eq:dist}
 \|uu^{\mathsf T}-vv^{\mathsf T}\|_F^2=2-2\ip uv^2 \qquad(\|u\|=\|v\|=1).
\end{equation}
So $X_k$ has diameter $\sqrt2$, attained exactly by pairs of orthogonal lines, and Borsuk's bound for
$X_k$ would read $b(X_k)\le N_k$.

The main theorem of \cite{OAI} states that $X_4$ cannot be covered by ten sets of diameter less than
$\sqrt2$; thus $b(X_4)\ge11$. The paper \cite{OAI} remarks that this does not determine the exact value
of $b(X_4)$, and it reaches dimensions $d>9$ by adjoining points to $X_4$, which gives no information
about $X_k$ for $k\ge5$. The value $b(X_4)=11$ was established afterwards by others (see
Section~\ref{sec:related}). Here we treat $k\ge5$.

\begin{theorem}[Lower bound]\label{thm:A}
Assume the results of \cite{OAI} listed in Section~\ref{sec:source}. Then for every $k\ge4$ the set $X_k$
cannot be covered by $N_k$ subsets of diameter less than $\sqrt2$. That is,
\[
 b(X_k)\ \ge\ \frac{k(k+1)}2+1\ =\ d_k+2\qquad(k\ge4).
\]
\end{theorem}

In particular each $X_k$ with $k\ge4$ is itself a compact counterexample to Borsuk's assertion, in
dimension $d_k=9,14,20,27,35,\dots$ For large $k$ this was known from the Frankl--Wilson theorem
\cite[Section~2.3]{KalaiSurvey}; see Section~\ref{sec:related} for the range in which Theorem~\ref{thm:A}
is the best known bound.

\begin{theorem}[A cover by sixteen sets]\label{thm:B}
The set $X_5\subset\R^{14}$ is the union of $16$ compact sets, each of squared diameter at most
$6032/3025<2$. The sets are the cells of the nearest-line partition of $\RP^4$ described in
Section~\ref{sec:sixteen}; it is invariant under a group isomorphic to the symmetric group $S_6$.
\end{theorem}

\begin{corollary}\label{cor:sixteen}
Given the results of \cite{OAI} listed in Section~\ref{sec:source}, $b(X_5)=16=d_5+2$.
\end{corollary}

Theorem~\ref{thm:B} does not depend on \cite{OAI}. Its proof is computer-assisted in one step only: the
list of extreme rays of two explicit polyhedral cones in $\R^5$ is produced by an exhaustive exact
enumeration (Section~\ref{sec:verification}).

\begin{theorem}[Six-dimensional space]\label{thm:C}
The set $X_6\subset\R^{20}$ is the union of $\Ksix$ compact sets of diameter less than $\sqrt2$.
Given the results of \cite{OAI} listed in Section~\ref{sec:source},
\[
 22\ \le\ b(X_6)\ \le\ \Ksix .
\]
\end{theorem}

The covers in Theorems~\ref{thm:B} and~\ref{thm:C} are of the following kind. Given vectors
$a_1,\dots,a_K$ spanning $\R^k$, assign each line $[u]$ to an index $i$ maximising $|\ip u{a_i}|$.
We call the partition \emph{acute} if no cell contains two orthogonal lines. With the cones $C_i$ of
\eqref{eq:cell} below, which are convex and pointed, a cell contains no two orthogonal lines if and only
if $\ip uv>0$ for all nonzero $u,v\in C_i$.

\begin{proposition}[Acute partitions give triangulations]\label{prop:triang}
If $a_1,\dots,a_K$ span $\R^k$ and their nearest-line partition is acute, then there is a centrally
symmetric simplicial $k$-polytope with at most $2K$ vertices whose boundary complex, divided by the
antipodal map, is a triangulation of $\RP^{k-1}$. In particular $K$ is at least the minimum number
$\nu(\RP^{k-1})$ of vertices of a triangulation of $\RP^{k-1}$.
\end{proposition}

For unweighted lines with covering radius below $\pi/4$ this argument appears in \cite{EPD} (file
\texttt{seats/seatW\_world.md}), where it is combined with Walkup's theorem for ten lines in $\R^4$ and
with the bound of Arnoux and Marin for $N_k$ lines in $\R^k$, $k\ge4$. Proposition~\ref{prop:triang}
extends it from caps to weighted nearest-line cells with no orthogonal pair; Theorem~\ref{thm:A} removes
the restriction to caps.

It is known that $\nu(\RP^{1})=3$, $\nu(\RP^{2})=6$, $\nu(\RP^3)=11$ \cite{Walkup},
$\nu(\RP^4)=16$ \cite{AM,Lutz} and $\nu(\RP^5)=24$ (\cite{Lutz,GSY} for the constructions,
\cite{Chang} for the lower bound). Hence:

\begin{corollary}\label{cor:table}
Given the results of \cite{OAI}, $b(X_k)=\nu(\RP^{k-1})$ for $k=2,3,4,5$, the common values being
$3,6,11,16$. By Proposition~\ref{prop:triang} and \cite{Chang}, an acute nearest-line partition of
$\RP^5$ needs at least $24$ lines; without \cite{Chang} the bound is $22$ \cite{AM}.
\end{corollary}

For $k=2,3,4$ this combines earlier results (Section~\ref{sec:related}) with the known values of
$\nu$; the case $k=5$ is Corollary~\ref{cor:sixteen}. The second statement shows that the method of
Theorem~\ref{thm:C} cannot reach the lower bound $22$; whether $b(X_6)=24$ is open
(Section~\ref{sec:questions}).

\subsection*{Organisation} Section~\ref{sec:source} recalls the results of \cite{OAI} that are used.
Section~\ref{sec:lower} proves Theorem~\ref{thm:A}. Section~\ref{sec:acute} contains the lemma on
acute cells, Section~\ref{sec:sixteen} the cover of $X_5$, Section~\ref{sec:six} the covers of $X_6$,
and Section~\ref{sec:triang} the link with triangulations. Section~\ref{sec:verification} describes
the exact computations and how to repeat them. Related work is discussed in
Section~\ref{sec:related}.

\section{Results taken from the source}\label{sec:source}

We use the following definitions and statements of \cite{OAI}, with its numbering. Let $V$ be a Euclidean
space of dimension $k$ and $\PP(V)$ its space of lines.

\begin{itemize}
\item \emph{Definition 2.3 and the text following it.} A smooth map $f=(f_1,\dots,f_m)\colon\PP(V)\to\R^m$ is \emph{admissible}
if every $f_i$ is nonnegative, $\sum_if_i=1$, and $S(x)\cap S(y)=\varnothing$ whenever $x\perp y$,
where $S(x)=\{i:f_i(x)>0\}$. The restriction of an admissible map to $\PP(W)$, for a nonzero subspace
$W\subseteq V$, is admissible, and coordinates vanishing identically may be omitted. The
\emph{support complex} of $f$ consists of the sets $I\subseteq S(x)$, $x\in\PP(V)$; its maximal faces
are called facets.
\item \emph{Lemma 2.4.} If $X_k$ is covered by at most $m$ subsets of diameter less than $\sqrt2$,
then there is an admissible map $\PP(\R^k)\to\R^m$.
\item \emph{Proposition 4.1.} If $k\ge2$, every admissible map on $\PP(\R^k)$ with $m$ labels has
$m\ge N_k$.
\item \emph{Theorem 4.3.} If $k\ge3$ and $m=N_k$, every facet of the support complex of an admissible
map on $\PP(\R^k)$ has exactly $k$ elements.
\item \emph{Theorem 6.5.} There is no admissible map $\RP^3\to\Delta^9$, that is, none on $\PP(\R^4)$
with ten labels.
\end{itemize}

We have not re-proved these statements. The main theorem of \cite{OAI} (its Theorem 1.1, which rests on
Theorem 6.5) has a formal proof in the development accompanying \cite{OAI}; that development is specific to
$\R^4$. Proposition 4.1 and Theorem 4.3 are used below in dimensions $k\ge5$, where we rely on the
written proofs.

\section{The lower bound}\label{sec:lower}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
Let $\mathrm P(k)$ be the statement: there is no admissible map on $\PP(\R^k)$ with at most $N_k$
labels. An admissible map with fewer than $m$ labels becomes one with exactly $m$ labels after adding
zero coordinates, so $\mathrm P(4)$ is Theorem 6.5 of \cite{OAI}.

Assume $\mathrm P(k)$ for some $k\ge4$ and let $f$ be an admissible map on $\PP(\R^{k+1})$ with
$m\le N_{k+1}$ labels. By Proposition 4.1 of \cite{OAI}, $m=N_{k+1}$. The support complex is finite and
nonempty, so it has a facet $I$, and by Theorem 4.3 of \cite{OAI} (applied in dimension $k+1\ge3$) we have
$|I|=k+1$. Choose a line $x_0$ with $S(x_0)=I$. Every line $y\perp x_0$ satisfies
$S(y)\cap I=\varnothing$. Hence on $\PP(x_0^\perp)$ the coordinates $f_i$ with $i\in I$ vanish
identically, and the remaining $N_{k+1}-(k+1)=N_k$ coordinates are smooth, nonnegative and sum to
one. Orthogonality of lines in $x_0^\perp$ is the same in $x_0^\perp$ and in $\R^{k+1}$, so the
restriction of $f$ to $\PP(x_0^\perp)\cong\PP(\R^k)$ is an admissible map with $N_k$ labels. This
contradicts $\mathrm P(k)$. Therefore $\mathrm P(k+1)$ holds, and by induction $\mathrm P(k)$ holds
for all $k\ge4$.

If $X_k$ were covered by $N_k$ sets of diameter less than $\sqrt2$, Lemma 2.4 of \cite{OAI} would give an
admissible map on $\PP(\R^k)$ with $N_k$ labels, contrary to $\mathrm P(k)$.
\end{proof}

\begin{remark}
Restriction to the orthogonal complement of a line is the device used in \cite{OAI} itself, in the proof
of its Theorem 4.3 and in its Lemma 6.1. The induction above only records what it gives for
$k\ge5$.
\end{remark}

\section{Acute cells}\label{sec:acute}

Let $E$ be a Euclidean space of dimension $n$ and let $a_1,\dots,a_K\in E$ span $E$. Put
\begin{equation}\label{eq:cell}
 C_i=\{u\in E:\ \ip u{a_i}\ge|\ip u{a_j}|\ \text{for all } j\},\qquad
 \Lambda_i=\{[u]: u\in C_i,\ u\neq0\}\subseteq\PP(E).
\end{equation}

\begin{lemma}[Acute cells]\label{lem:acute}
\begin{enumerate}
\item[(a)] $\PP(E)=\Lambda_1\cup\dots\cup\Lambda_K$.
\item[(b)] Each $C_i$ is a pointed polyhedral cone, hence the conic hull of its finitely many extreme
rays. Each extreme ray is the solution line of $n-1$ linearly independent equations among
$\ip u{a_i-a_j}=0$, $\ip u{a_i+a_j}=0$ $(j\neq i)$.
\item[(c)] Suppose $C_i\neq\{0\}$ and $\ip r{r'}>0$ for all unit vectors $r,r'$ spanning extreme rays of $C_i$, and let
$c_i$ be the least such value. Then $\ip uv\ge c_i\|u\|\|v\|$ for all $u,v\in C_i$. Consequently
$\Lambda_i$ is compact, contains no two orthogonal lines, and the set of projectors
$\{P_x:x\in\Lambda_i\}$ has squared Frobenius diameter exactly $2-2c_i^2<2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $u\neq0$ choose $i$ maximising $|\ip u{a_i}|$; then $u$ or $-u$ lies in $C_i$.

(b) $C_i$ is defined by the $2(K-1)$ linear inequalities $\ip u{a_i\mp a_j}\ge0$. If $u$ and $-u$
both lie in $C_i$ then $\ip u{a_i}=0$, hence $\ip u{a_j}=0$ for all $j$, hence $u=0$ because the
$a_j$ span. A pointed polyhedral cone is generated by its extreme rays, and an extreme ray is a
one-dimensional face, on which the tight inequalities have rank $n-1$.

(c) Let $r_1,\dots,r_M$ be unit vectors on the extreme rays and $u=\sum_p\alpha_pr_p$ with
$\alpha_p\ge0$, $u\ne0$, and let $v\in C_i$, $v\neq0$. Writing $v$ in the same way gives
$\ip{r_p}v>0$ for every $p$. Then $\ip uv\ge(\sum_p\alpha_p)\min_p\ip{r_p}v$ and
$\|u\|\le\sum_p\alpha_p$, so $\ip uv/\|u\|\ge\min_p\ip{r_p}v$. Applying the same argument to $v$ with
$r_p$ fixed gives $\ip{r_p}v\ge c_i\|v\|$ for every $p$, hence $\ip uv\ge c_i\|u\|\|v\|$. The remaining assertions follow from \eqref{eq:dist};
the value $c_i$ is attained by a pair of extreme rays.
\end{proof}

The argument of (c) is the one used for six lines in $\R^3$ in \cite[proof of Theorem~31]{K1}.

By \eqref{eq:dist} and Lemma~\ref{lem:acute}, if every cell satisfies the hypothesis of (c), then
$X_n$ (for $E=\R^n$) is covered by $K$ compact sets of diameter less than $\sqrt2$, so
$b(X_n)\le K$. Verifying the hypothesis is a finite computation with rational numbers when the $a_i$
are rational.

We shall also use the following observation.

\begin{lemma}[Restriction]\label{lem:restrict}
Let the nearest-line partition of $a_1,\dots,a_K\in E$ be acute, let $x_0\neq0$, and let
$I=\{i: x_0\in C_i\cup(-C_i)\}$. Let $\pi$ be the orthogonal projection onto $H=x_0^\perp$. Then the
vectors $\pi a_j$, $j\notin I$, span $H$, and their nearest-line partition in $H$ is acute, with cells
$C_j\cap H$.
\end{lemma}

\begin{proof}
For $u\in H$ we have $\ip u{a_j}=\ip u{\pi a_j}$. If $i\in I$ and $u\in C_i\cap H$, then $u$ and
$\pm x_0$ are orthogonal vectors of $C_i$, so $u=0$ by acuteness. Let $u\in H$ be nonzero and let $j$
maximise $|\ip u{a_j}|$ over all indices; then $\pm u\in C_j$, so $j\notin I$. This shows that the
cell of $\pi a_j$ ($j\notin I$) with respect to the vectors $\pi a_l$, $l\notin I$, equals
$C_j\cap H$, and that the $\pi a_l$, $l\notin I$, span $H$ (no nonzero $u\in H$ is orthogonal to all
of them). A subset of an acute cell is acute.
\end{proof}

\section{Sixteen sets for the projector set of five-dimensional space}\label{sec:sixteen}

Let $E=\{u\in\R^6:u_1+\dots+u_6=0\}$ with the inner product of $\R^6$; it is isometric to $\R^5$.
For $T\subseteq\{1,\dots,6\}$ write $\one_T$ for its indicator vector, $\one=\one_{\{1,\dots,6\}}$,
and $u(T)=\sum_{i\in T}u_i$. Consider the sixteen vectors of $E$
\begin{align*}
 a_i&=3\,(6e_i-\one)=(-3,\dots,-3,15,-3,\dots,-3) &&(1\le i\le6),\\
 a_S&=7\,(\one_S-\one_{S^c}) &&(|S|=3,\ 1\in S),
\end{align*}
six ``simplex'' vectors and ten ``balanced'' vectors, one for each splitting $\{S,S^c\}$ of
$\{1,\dots,6\}$ into two triples (note $a_{S^c}=-a_S$). With unit weights these are the $32$ points
whose convex hull was computed by Datta, as reported in \cite[p.~5]{Balagopalan}, to be a simplicial
polytope with boundary the double cover of Lutz's $16$-vertex triangulation of $\RP^4$. For $u\in E$,
\[
 \ip u{a_i}=18\,u_i,\qquad \ip u{a_S}=14\,u(S).
\]
The symmetric group $S_6$ permutes coordinates and preserves the configuration up to signs. The cells
\eqref{eq:cell} are
\begin{align*}
 C_i&=\{u\in E:\ u_i\ge|u_j|\ (\text{all }j),\ \ 9u_i\ge7|u(T)|\ (\text{all triples }T)\},\\
 C_S&=\{u\in E:\ u(S)\ge|u(T)|\ (\text{all triples }T),\ \ 7u(S)\ge9|u_j|\ (\text{all }j)\}.
\end{align*}

\begin{proposition}\label{prop:rays}
\begin{enumerate}
\item[(a)] The cone $C_1$ has exactly $45$ extreme rays, spanned by the vectors
$(7\mid w)$ where $w\in\R^5$ runs over the distinct arrangements of
\[
 (-7,-3,1,1,1)\ \ [20],\qquad (-7,-1,-1,-1,3)\ \ [20],\qquad (-3,-3,-3,-3,5)\ \ [5].
\]
\item[(b)] For $S=\{1,2,3\}$ the cone $C_S$ has exactly $48$ extreme rays, spanned by the vectors
$(p\mid q)$, $p\in\R^S$, $q\in\R^{S^c}$, where $p$ and $q$ run independently over the distinct
arrangements of
\begin{align*}
 &(-3,5,7\mid-3,-3,-3)\ \ [6], & &(-1,3,7\mid-7,-1,-1)\ \ [18],\\
 &(1,1,7\mid-7,-3,1)\ \ [18], & &(3,3,3\mid-7,-5,3)\ \ [6].
\end{align*}
\item[(c)] All these vectors have squared length $110$. The least inner product of two of the $45$
vectors in (a) is $10$, and of two of the $48$ vectors in (b) is $6$.
\end{enumerate}
\end{proposition}

\begin{proof}
That each listed vector lies in the cone, and that $n-1=4$ independent inequalities are tight at it,
is checked by substitution. For example $u=(7,-7,-3,1,1,1)$ has $9u_1=63=9|u_2|$ and
$7|u(T)|=63$ for $T=\{1,4,5\},\{1,4,6\},\{1,5,6\}$ (and their complements, which give the same
inequalities), all other quantities being smaller. That there are
no further extreme rays is the result of the exhaustive enumeration described in
Section~\ref{sec:verification}.

(c) The squared lengths are $49+49+9+3=110$, $49+49+3+9=110$, $49+36+25=110$ in (a) and
$83+27$, $59+51$, $51+59$, $27+83$ in (b). For the inner products in (a) one has
$\ip uv=49+\ip w{w'}$, and by the rearrangement inequality the least value of $\ip w{w'}$ over
arrangements is obtained by pairing the increasing order of $w$ with the decreasing order of $w'$.
This gives the six minima
\[
 49-19,\quad 49-39,\quad 49-3,\quad 49-27,\quad 49-35,\quad 49-35
\]
for the pairs of types $(1,1),(2,2),(3,3),(1,2),(1,3),(2,3)$, that is $30,10,46,22,14,14$, the
least being $10$. In (b) the two blocks can be arranged independently, so the same argument applies
to each block and the least inner products for the pairs of types are
\[
\begin{array}{c|cccc}
   & 1 & 2 & 3 & 4\\\hline
 1 & 10 & 14 & 18 & 54\\
 2 &    & 10 & 6  & 18\\
 3 &    &    & 10 & 14\\
 4 &    &    &    & 10
\end{array}
\]
The least value $6$ is attained, for example, by $(-1,3,7\mid-7,-1,-1)$ and $(7,1,1\mid1,-3,-7)$.
The script also computes all pairwise inner products directly.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
By symmetry every cell is the image of $C_1$ or of $C_{\{1,2,3\}}$ under a coordinate permutation,
possibly composed with $u\mapsto-u$. By Proposition~\ref{prop:rays} all pairs of extreme rays of a
cell have positive inner product, with cosines at least $10/110=1/11$ for the six cells $C_i$ and at
least $6/110=3/55$ for the ten cells $C_S$. Lemma~\ref{lem:acute} gives sixteen compact sets covering
$\PP(E)\cong\RP^4$, none containing two orthogonal lines, and the corresponding sets of projectors
have squared diameter at most $2-2(3/55)^2=6032/3025$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:sixteen}]
Theorem~\ref{thm:A} with $k=5$ gives $b(X_5)\ge16$ and Theorem~\ref{thm:B} gives $b(X_5)\le16$.
\end{proof}

\begin{remark}[Eleven sets in dimension four]\label{rem:eleven}
The vector $x_0=(7,-3,-3,-3,-3,5)$ spans an extreme ray of $C_1$; exactly five of the sixteen
quantities $|\ip{x_0}{a}|$ attain the maximum $126$, namely for $a_1$ and for the four balanced
vectors with $\{1,6\}\subset S$. By Lemma~\ref{lem:restrict} the remaining eleven vectors, projected to
$x_0^\perp\cap E\cong\R^4$, define an acute nearest-line partition of $\RP^3$. This reproves the bound
$b(X_4)\le11$ of Section~\ref{sec:related}. An exact computation gives least cosine $328/4301$ for this
partition.
\end{remark}

\section{The projector set of six-dimensional space}\label{sec:six}

\subsection{A symmetric cover by 32 sets}
In $\R^6$ with its standard inner product consider the $32$ vectors
\begin{align*}
 &2\cdot\one_S-4\cdot\one_{S^c}, &&|S|=3 &&(20\text{ vectors}),\\
 &8e_i-2\cdot\one, \text{ the permutations of }(6,-2,-2,-2,-2,-2) && &&(6\text{ vectors}),\\
 &6e_i+\one, \text{ the permutations of }(7,1,1,1,1,1) && &&(6\text{ vectors}).
\end{align*}
The configuration is invariant under permutations of the coordinates.

\begin{proposition}\label{prop:thirtytwo}
The nearest-line partition of these $32$ vectors is acute. The three types of cells have $108$, $146$
and $96$ extreme rays respectively, and the least cosines between extreme rays of a cell are
$1/122$, $1/\sqrt{2716}$ and $1/\sqrt{7503}$. Hence $X_6$ is covered by $32$ compact sets of squared
diameter at most $2-2/122^2=14883/7442$.
\end{proposition}

\begin{proof}
Exact enumeration of the extreme rays of all $32$ cells and of their pairwise inner products
(Section~\ref{sec:verification}), followed by Lemma~\ref{lem:acute}.
\end{proof}

A second symmetric example, with a larger least cosine but more lines, lives in the hyperplane
$\{u\in\R^7:\sum u_i=0\}$: the seven vectors $4(7e_i-\one)$ and the $35$ vectors
$3(4\cdot\one_S-3\cdot\one_{S^c})$, $|S|=3$. Its nearest-line partition is acute with least cosine
$1/20$ (cells with $186$ and $102$ extreme rays), giving a cover of $X_6$ by $42$ sets of squared
diameter at most $399/200$. It is the direct analogue of the configuration of
Section~\ref{sec:sixteen}.

\subsection{A cover by 31 sets}
Deleting one of the twenty vectors of the first type from the configuration of
Proposition~\ref{prop:thirtytwo} and re-optimising the remaining 31 vectors numerically, then
rounding to integers, gives the vectors of Table~\ref{tab:best} in the Appendix.

\begin{proposition}\label{prop:best}
The nearest-line partition of the $31$ integer vectors of Table~\ref{tab:best} is acute; the least
cosine between two extreme rays of a cell is greater than $0.0065$ (the $31$ cells have $7134$ extreme rays
in all). Hence $X_6$ is covered by $31$ compact sets of diameter less than $\sqrt2$.
\end{proposition}

\begin{proof}
Exact enumeration as before (Section~\ref{sec:verification}), followed by Lemma~\ref{lem:acute}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:C}]
The lower bound is Theorem~\ref{thm:A} with $k=6$. The upper bound is
Proposition~\ref{prop:best}.
\end{proof}

\begin{remark}[Numerical experience]\label{rem:numerics}
These statements are observations, not theorems. Maximising the least same-cell cosine over
configurations of $K$ weighted lines in $\R^6$ by a gradient method from random starting points, we
found acute partitions for $K=33,34,36$ (those with $K=33$ and $K=34$ we also certified exactly; files \texttt{R6\_K33.json} and
\texttt{R6\_K34.json}) and none for
$K\le32$ (best values about $-0.003$ for $K=32$, $-0.007$ for $K=31$, $-0.025$ for $K=28$, $-0.04$ for
$K=24$). The symmetric configuration of Proposition~\ref{prop:thirtytwo} was found by a separate
search over $S_6$-invariant families, and the configuration of Table~\ref{tab:best} by deleting one
vector from it and re-optimising. Repeating this step from the $31$-line configuration (six choices
of the deleted vector), and deleting two vectors from the $32$-line configuration (four choices),
gave no acute partition with $30$ lines; the best least cosine reached was negative and tended to
$0$ under further optimisation (about $-10^{-5}$). The $24$ lines through the vertices of the centrally symmetric
polytope of \cite{GSY} do not give an acute partition (least same-cell cosine $-0.047$ at the
parameters of \cite{GSY}, and about $-0.030$ after local optimisation of all coordinates). In $\R^4$
and $\R^5$ the same random search finds acute partitions with $11$ and $16$ lines and none with fewer.
\end{remark}

\section{Acute partitions and triangulations}\label{sec:triang}

\begin{proof}[Proof of Proposition~\ref{prop:triang}]
Let $P=\operatorname{conv}\{\pm a_1,\dots,\pm a_K\}$. Since the $a_i$ span, $0$ is an interior point
of $P$, and $h(u)=\max_i|\ip u{a_i}|$ is the support function of $P$. Thus
$C_i=\{u:\ip u{a_i}=h(u)\}$ is the normal cone of $P$ at $a_i$; it has nonempty interior exactly
when $a_i$ is a vertex of $P$.

\emph{Step 1: acuteness is stable.} Let $c>0$ be the least cosine between two vectors of a common
cell. If $a^{(m)}\to a$ and $u_m$ is a unit vector in the cell $C_i(a^{(m)})$, then every limit
point of $(u_m)$ lies in $C_i(a)$, because the defining inequalities are closed. By compactness,
for every $\varepsilon>0$ the unit vectors of $C_i(a')$ lie within $\varepsilon$ of unit vectors of
$C_i(a)$ once $a'$ is close enough to $a$ (and $C_i(a')=\{0\}$ if $C_i(a)=\{0\}$). So the partition of
$a'$ is acute for all $a'$ near $a$. We may therefore assume that the coordinates of
$a_1,\dots,a_K$ are algebraically independent, and then $P$ is simplicial.

\emph{Step 2: antipodal vertices have disjoint stars.} Let $v,w$ be vertices of $P$. They lie in a
common facet if and only if their normal cones share a nonzero vector. If both $w$ and $-w$ shared a
facet with $v$, there would be nonzero $u\in C(v)\cap C(w)$ and $u'\in C(v)\cap C(-w)=C(v)\cap(-C(w))$.
Acuteness of $C(v)$ gives $\ip u{u'}>0$ and acuteness of $C(w)$ gives $\ip u{-u'}>0$, a contradiction.
For $w=v$ the same conclusion holds because $C(v)\cap(-C(v))=\{0\}$. Hence the closed stars of $v$ and
$-v$ in the boundary complex of $P$ have no common vertex.

\emph{Step 3.} The boundary complex of $P$ is a simplicial $(k-1)$-sphere with the free involution
$x\mapsto-x$. When the closed stars of antipodal vertices are disjoint, the quotient is a simplicial
complex, and it triangulates $\RP^{k-1}$ (see \cite[Section~2]{GSY}; the bundle \cite{EPD} refers to
\cite[Proposition~8.1]{Walkup} for the same fact). The reason is short. No face contains two antipodal
vertices, so the quotient map is injective on each face. If two faces $F$ and $G$ with $G\neq\pm F$ had
the same image, there would be $f,f'\in F$ with $f'\in G$ and $-f\in G$; then $f'$ would be adjacent to
both $f$ and $-f$, which Step~2 excludes. So the faces of the quotient are exactly the antipodal pairs of
faces of the boundary complex, and the quotient of the sphere by the free involution is $\RP^{k-1}$. The
quotient has at most $K$ vertices.
\end{proof}

\begin{remark}[Observed nerves]
The polytope $P$ of the configuration of Section~\ref{sec:sixteen} is simplicial. Its quotient has
face numbers $(16,120,330,375,150)$, Euler characteristic $1$, and its $150$ facets fall into two
classes of sizes $30$ and $120$ according to whether they contain one or two simplex vertices. These
are the face-number and orbit data of the $16$-vertex triangulation of $\RP^4$ of Lutz
\cite{Lutz,Balagopalan}, whose automorphism group is $S_6$ with vertex orbits of sizes $6$ and $10$.
An exact search confirms that the quotient is isomorphic to Lutz's complex (facet list \texttt{RP4} of
his manifold page), with exactly $720$ isomorphisms. The eleven-line partition of
Remark~\ref{rem:eleven} has nerve with face numbers $(11,51,80,40)$; it is isomorphic to Walkup's minimal
triangulation of $\RP^3$ \cite{Walkup} (facet list \texttt{RP3} of the same page, $48$ isomorphisms). All
these numbers are produced by the exact scripts.
\end{remark}

\section{Verification}\label{sec:verification}

All computer steps use integers and rational numbers only. The scripts are plain Python~3 with no
dependencies and are in the folder \texttt{cert/} accompanying this paper.

\subsection*{Exhaustive enumeration}
This is the script \texttt{certify.py}.
For a cell $C_i$ in a space of dimension $n$ with $K$ lines there are $2(K-1)$ inequalities. For each
of the $\binom{2K-2}{n-1}$ choices of $n-1$ inequalities the script forms the integer vector
orthogonal to the chosen normals (a generalised cross product, zero exactly when the normals are
dependent), and keeps it, or its negative, when it satisfies all $2(K-1)$ inequalities. By
Lemma~\ref{lem:acute}(b) this produces every extreme ray. The script also checks that the normals
span, and then tests $\ip r{r'}>0$ for all pairs of rays, recording the least value of
$\ip r{r'}^2/(\|r\|^2\|r'\|^2)$ as a fraction. For the hyperplane $E$ of
Section~\ref{sec:sixteen} it uses the basis $e_j-e_6$ $(1\le j\le5)$ with its Gram matrix.
The command
\begin{center}\texttt{python3 certify.py R5 3 7}\end{center}
examines $16\times\binom{30}{4}=438\,480$ quadruples in a few seconds and ends with a line beginning
{\small\begin{center}\texttt{PASS: K=16 cells in dimension n=5; 750 extreme rays in all; min cos\^{}2 \dots{} = 9/3025}\end{center}}
The command \texttt{python3 extras.py orbits} prints the lists of Proposition~\ref{prop:rays}, and
\texttt{python3 extras.py nerve} the face numbers and the data of Remark~\ref{rem:eleven}.

\subsection*{Graph search}
This is the script \texttt{certify\_bfs.py}. In dimension six the exhaustive enumeration is slow in our
pure-Python implementation, and we use a second exact method. The polytope
$Q_i=C_i\cap\{\ip u{a_i}=1\}$ is bounded. Starting from an exact vertex (found by moving from $a_i$
along faces; the script checks that $a_i\in C_i$), the script visits neighbours: at a vertex $r$ with tight set $T(r)$, each choice of
$n-2$ tight inequalities whose normals together with $a_i$ are independent determines a line through
$r$; if the line leaves $r$ inside $Q_i$, its other end is a vertex. Every edge of $Q_i$ at $r$ arises
in this way, also at degenerate vertices, and the graph of a polytope is connected, so the search
terminates with the complete vertex list. The pairwise test is then the same. Both methods were run
on the configuration of Section~\ref{sec:sixteen} and returned the same $750$ rays. The commands
\begin{center}
\texttt{python3 certify\_bfs.py R6S6 2 4 6 2 7 1}\\ \texttt{python3 certify\_bfs.py R6S7 4 3}
\end{center}
certify the two configurations of Section~\ref{sec:six} (output files \texttt{out\_R6\_32.txt} and
\texttt{out\_R6\_42.txt}). The configuration of Table~\ref{tab:best} is stored in
\texttt{R6\_K31.json} and certified by
\begin{center}\texttt{python3 certify\_bfs.py file R6\_K31.json}\end{center}
(output file \texttt{out\_R6\_31.txt}). Each of these runs takes less than a minute.

\subsection*{Isomorphism with known triangulations}
Two further scripts recompute the nerves with a separate exact enumeration and compare them, by
exhaustive backtracking, with the facet lists of the $16$-vertex triangulation of $\RP^4$ and the
$11$-vertex triangulation of $\RP^3$ taken from Lutz's manifold page. The commands are
\begin{center}
\texttt{python3 ref\_lutz\_iso.py lutz\_RP4.txt}\\
\texttt{python3 ref\_walkup\_iso.py lutz\_RP3.txt}
\end{center}
and they report $720$ and $48$ isomorphisms respectively (output files \texttt{out\_iso\_lutz.txt}
and \texttt{out\_iso\_walkup.txt}).

\subsection*{Independent checks}
As a safeguard against programming errors we also computed the vertices of all cells in floating
point with a standard convex-hull library (same numbers of vertices and the same least cosines to six
digits), solved $400$ random linear programs on each cell of the $16$-cover (every optimum is one of
the listed rays), and sampled $600\,000$ random lines (least same-cell cosine observed $0.0695$, above
the exact minimum $3/55=0.0545$). These checks are not part of the proofs.

\section{Related work}\label{sec:related}

\emph{The source.} The statement $b(X_4)\ge11$, the reduction of covers to admissible maps, and the
structure theorem at $N_k$ labels are due to \cite{OAI}. The projector model of the Kahn--Kalai
construction is classical. Kalai \cite[Sections~2.3--2.4]{KalaiSurvey} describes the set $X_k$ (his
$C_3$), notes that by the Frankl--Wilson theorem the number of sets of smaller diameter needed grows
exponentially in $k$, and remarks that his Conjecture 2.8 would make $C_3$ a counterexample ``for $d>70$
or so''.

\emph{The value $b(X_4)=11$.} Numerical covers of $X_4$ by eleven sets were reported on 9 and 10
October 2026 (eleven caps in \cite{NMR}, nearest-line partitions in \cite{ACPRK}). The first exact proof
is the certificate of 20 October 2026 in \cite{EPD}, which verifies by rational vertex enumeration that
eleven explicit lines have covering radius below $45^\circ$. The record \cite{CI} (December 2026) gives
explicit cells and a formal proof. We do not claim this result; Remark~\ref{rem:eleven} is a by-product.

\emph{The values $b(X_2)=3$ and $b(X_3)=6$.} $X_2$ is a circle. For $X_3$ the six lines through the
vertices of a regular icosahedron give an acute partition. This cover is Proposition 7 of Arman,
Bondarenko, Prymak and Radchenko \cite{ABPR} (5 November 2026), whose Section 5 also identifies the nerve
of a six-set cover with the six-vertex triangulation of $\RP^2$; see also Torjusen \cite{Torjusen} and
Kolpakov \cite[version 3, Theorem~31]{K1}. The lower bound is Proposition 4.1 of \cite{OAI}.
The complex projective plane, embedded by projectors in dimension eight, has Borsuk number nine
\cite{Kang,Li,K1}, so it is not a counterexample.

\emph{Larger $k$ and finite sets.} Kolpakov \cite{K2} constructs finite subsets of $X_9\subset\R^{44}$
requiring at least $46=d_9+2$ parts, using counting and measure arguments on orthogonality graphs;
for finite sets this is far stronger than what compactness arguments give, since every finite subset
of $X_4$ can be covered by eight sets of smaller diameter \cite{Voronov}. (The reason holds for all $k$:
generic coordinate hyperplanes cut the sphere into $2^k$ open orthants without orthogonal pairs, so every
finite subset of $X_k$ is covered by $2^{k-1}$ sets; for $k=5$ this is $16$.) The double-cap theorem
claimed in \cite{IGPBF}, with \cite[Corollary~2]{Glazyrin}, gives
$b(X_k)>1/I_{1/2}\bigl(\tfrac{k-1}2,\tfrac12\bigr)$, where $I$ is the regularised incomplete beta
function; that is at least $9,14,21,31,46,67$ parts for $k=5,\dots,10$. Since the double cap contains no
orthogonal pair, no measure argument can do better. Theorem~\ref{thm:A} is therefore the stronger bound
exactly for $k\le8$; the two agree at $k=9$, where Kolpakov \cite{K2} obtains $46$ already for finite
sets, and the measure bound is stronger for $k\ge10$. Kolpakov \cite{K1} also determines Borsuk numbers of projections and affine images of $X_4$
and of the complex projector set.

\emph{Triangulations.} Arnoux and Marin \cite{AM} proved $\nu(\RP^n)\ge\binom{n+2}2+1$ for $n\ge3$,
which is the bound $N_k+1$ with $n=k-1$; Theorem~\ref{thm:A} is its analogue for covers. For large $n$
the truth is very different: Adiprasito, Avvakumov and Karasev \cite{AAK} construct triangulations of
$\RP^n$ with $e^{(1/2+o(1))\sqrt n\log n}$ vertices, and a lower bound of the form $\exp(\Omega(\sqrt n))$
is given in \cite{FHMNV}. As explained after Proposition~\ref{prop:triang}, the passage from covers by
caps to triangulations, and the resulting bound for $N_k$ lines, appear in \cite{EPD}. Walkup
\cite{Walkup} constructed an $11$-vertex triangulation of $\RP^3$ and Lutz \cite{Lutz} a $16$-vertex
triangulation of $\RP^4$ (see also \cite{Balagopalan}) and a $24$-vertex triangulation of $\RP^5$.
Guyer, Steinerberger and Yang \cite{GSY} realised a $24$-vertex triangulation of $\RP^5$ as the
quotient of the boundary of a centrally symmetric polytope, searching for polytopes whose
\emph{edges} join vertices with positive inner product; the acuteness condition used here is the
dual one, on normal cones. Chang \cite{Chang}, in a computer-assisted preprint, proved that every finite
simplicial triangulation of $\RP^5$ has at least $24$ vertices.

\section{Questions}\label{sec:questions}

\begin{enumerate}
\item
Is $b(X_6)$ equal to $22$, to $24$, or to another value in $[22,\Ksix]$? By
Proposition~\ref{prop:triang} and \cite{Chang}, a cover by fewer than $24$ sets cannot be an acute
nearest-line partition (without \cite{Chang}, fewer than $22$).

\item
Is $b(X_k)\ge\nu(\RP^{k-1})$ for all $k$, and for which $k$ does equality hold? Equality fails for all
large $k$, since $b(X_k)$ grows exponentially while $\nu(\RP^{k-1})$ is subexponential
\cite{AAK,FHMNV}. The inequality would
follow if the support complex of an admissible map always contained, in a suitable sense, a
triangulation of $\RP^{k-1}$; Theorem 4.3 of \cite{OAI} gives a pure $\mathbb F_2$-cycle with complete
$1$-skeleton only when the number of labels is exactly $N_k$.

\item
Does every admissible map on $\PP(\R^{k})$ have a point with at least $k$ positive coordinates?
Together with the restriction argument of Section~\ref{sec:lower} this would give
$m(k+1)\ge m(k)+k+1$ for the least number $m(k)$ of labels, and hence transfer any improvement of
the bound for one $k$ to all larger $k$.

\item
Is there an acute nearest-line partition of $\RP^5$ with $24$ lines, and for which $k$ is there one
with $\nu(\RP^{k-1})$ lines? For large $k$ there is none.

\item
Can the completeness of the ray lists in Proposition~\ref{prop:rays} be proved by hand, making
Theorem~\ref{thm:B} independent of computation?
\end{enumerate}

\appendix
\section{The 31 vectors of the cover in six-dimensional space}\label{app:table}

\begin{table}[h]
\centering\footnotesize
\begin{tabular}{rrrrrr}
\toprule
$314$ & $334$ & $-571$ & $314$ & $-589$ & $-561$\\
$322$ & $326$ & $-557$ & $-548$ & $263$ & $-636$\\
$320$ & $384$ & $-546$ & $-586$ & $-544$ & $338$\\
$347$ & $-549$ & $339$ & $321$ & $-552$ & $-596$\\
$323$ & $-566$ & $355$ & $-569$ & $317$ & $-567$\\
$316$ & $-584$ & $330$ & $-597$ & $-574$ & $261$\\
$319$ & $-543$ & $-603$ & $318$ & $316$ & $-581$\\
$324$ & $-570$ & $-573$ & $311$ & $-559$ & $361$\\
$296$ & $-562$ & $-592$ & $-598$ & $317$ & $293$\\
$-557$ & $358$ & $327$ & $304$ & $-560$ & $-588$\\
$-537$ & $336$ & $322$ & $-633$ & $312$ & $-539$\\
$-556$ & $344$ & $293$ & $-593$ & $-598$ & $273$\\
$-580$ & $260$ & $-585$ & $303$ & $309$ & $-603$\\
$-603$ & $259$ & $-572$ & $302$ & $-588$ & $322$\\
$-560$ & $330$ & $-588$ & $-542$ & $375$ & $306$\\
$-571$ & $-548$ & $325$ & $336$ & $362$ & $-566$\\
$-570$ & $-583$ & $297$ & $327$ & $-596$ & $277$\\
$-610$ & $-574$ & $274$ & $-574$ & $289$ & $325$\\
$-466$ & $-487$ & $-495$ & $455$ & $455$ & $461$\\
$919$ & $-288$ & $-264$ & $-291$ & $-264$ & $-278$\\
$-263$ & $929$ & $-285$ & $-244$ & $-278$ & $-282$\\
$-270$ & $-281$ & $932$ & $-276$ & $-276$ & $-254$\\
$-304$ & $-273$ & $-285$ & $907$ & $-290$ & $-292$\\
$-277$ & $-279$ & $-298$ & $-288$ & $909$ & $-281$\\
$-273$ & $-297$ & $-242$ & $-281$ & $-304$ & $917$\\
$983$ & $300$ & $277$ & $263$ & $177$ & $213$\\
$323$ & $976$ & $328$ & $140$ & $235$ & $231$\\
$320$ & $331$ & $969$ & $244$ & $229$ & $174$\\
$202$ & $147$ & $185$ & $999$ & $316$ & $307$\\
$125$ & $176$ & $225$ & $311$ & $1000$ & $308$\\
$192$ & $225$ & $119$ & $329$ & $349$ & $983$\\
\bottomrule
\end{tabular}
\caption{Integer vectors $a_1,\dots,a_{31}\in\R^6$ (one per row) whose nearest-line partition of $\RP^5$ is acute.}\label{tab:best}
\end{table}

\section*{Acknowledgment}
The author used AI tools to perform computations and help draft the paper.

\end{document}